\documentclass[11pt]{amsart}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{tikz}
\usetikzlibrary{calc,decorations.pathreplacing,arrows.meta}
\usepackage[hidelinks]{hyperref}
\usepackage{xcolor}

\definecolor{ink}{HTML}{1F2A44}
\definecolor{hot}{HTML}{C0392B}
\definecolor{cool}{HTML}{2E86C1}
\definecolor{mid}{HTML}{95A5A6}
\definecolor{wash}{HTML}{FCF3CF}
\definecolor{route}{HTML}{E67E22}
\definecolor{soft}{HTML}{D5D8DC}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\U}{\mathsf{U}}
\newcommand{\D}{\mathsf{D}}
\newcommand{\F}{\mathsf{F}}
\newcommand{\B}{\mathsf{B}}
\newcommand{\HH}{\mathsf{H}}
\newcommand{\LL}{\mathsf{L}}
\newcommand{\NN}{\mathsf{N}}
\newcommand{\lt}[1]{\mathsf{#1}}

\tikzset{
  arr/.style={-{Stealth[length=2.3mm]}, ink, thick, shorten >=3.2pt, shorten <=3.2pt},
  arrw/.style={-{Stealth[length=2.3mm]}, ink, thick, dashed, shorten <=3.2pt},
  dot/.style={circle, fill=ink, inner sep=1.5pt},
  rdot/.style={circle, fill=white, draw=ink, thick, inner sep=2.6pt},
}
\newcommand{\cols}[1]{\foreach \i in {1,...,#1} {
  \coordinate (u\i) at (1.25*\i,1.25); \coordinate (v\i) at (1.25*\i,0);}}
\newcommand{\pdots}[1]{\foreach \i in {1,...,#1} {\node[dot] at (u\i) {}; \node[dot] at (v\i) {};}}
\newcommand{\wrapF}[2]{\draw[arrw] (#1) -- ++(0.62,0); \draw[arr] ($(#2)+(-0.62,0)$) -- (#2);}
\newcommand{\wrapB}[2]{\draw[arr] ($(#1)+(0.62,0)$) -- (#1); \draw[arrw] (#2) -- ++(-0.62,0);}

\title[Colouring and orienting the prism]{Colouring and orienting the prism:\\ direct proofs of two formulas}
\author{Vamshi Jandhyala}
\date{28 November 2026}

\begin{document}

\begin{abstract}
The prism $L_n=C_n\times K_2$ has chromatic polynomial
$(q^2-3q+3)^n+(q-1)(3-q)^n+(q-1)(1-q)^n+q^2-3q+1$ and $7^n-2\cdot4^n-2^{n+1}+5$ acyclic orientations. The
chromatic polynomial goes back to Biggs, Damerell and Sands, who obtained it from a recurrence, and the orientation
count follows from it by Stanley's theorem on acyclic orientations. Stanley asks whether there are
direct combinatorial proofs. We give one for each. For orientations, every directed cycle is controlled either by a
single square or by a cycle that winds round the prism; the square-free orientations are counted by a parity
argument, and the winding ones by cutting words over a four-letter alphabet into blocks. For colourings, an
inclusion-exclusion over the horizontal edges produces the leading term at once, and the rest reduces to colourings
of an ordinary cycle.
\end{abstract}

\maketitle

\section{The question}

Take two copies of an $n$-cycle, one inside the other, and join corresponding vertices by $n$ spokes. The result is
the prism $L_n$: $2n$ vertices and $3n$ edges, the graph of an $n$-sided prism (Figure~\ref{fig:prism}). For $n=4$
it is the graph of a cube.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1]
  \begin{scope}
    \foreach \k in {1,...,6} {
      \coordinate (o\k) at ({90-60*(\k-1)}:2.0);
      \coordinate (i\k) at ({90-60*(\k-1)}:1.15);}
    \draw[ink, thick] (o1)--(o2)--(o3)--(o4)--(o5)--(o6)--cycle;
    \draw[ink, thick] (i1)--(i2)--(i3)--(i4)--(i5)--(i6)--cycle;
    \foreach \k in {1,...,6} {\draw[ink, thick] (o\k)--(i\k);
      \node[dot] at (o\k) {}; \node[dot] at (i\k) {};
      \node[font=\small, ink] at ($(o\k)!-0.28!(0,0)$) {$v_\k$};
      \node[font=\scriptsize, ink] at ($(i\k)!0.36!(0,0)$) {$u_\k$};}
    \node[font=\small] at (0,-2.95) {(a) $L_6$ drawn flat};
  \end{scope}
  \begin{scope}[xshift=3.2cm, yshift=-0.65cm]
    \cols{6}
    \foreach \i [evaluate=\i as \j using int(\i+1)] in {1,...,5} {
      \draw[ink, thick] (u\i)--(u\j); \draw[ink, thick] (v\i)--(v\j);}
    \foreach \i in {1,...,6} \draw[ink, thick] (u\i)--(v\i);
    \draw[ink, thick, dashed] (u6)--++(0.62,0); \draw[ink, thick, dashed] (u1)--++(-0.62,0);
    \draw[ink, thick, dashed] (v6)--++(0.62,0); \draw[ink, thick, dashed] (v1)--++(-0.62,0);
    \pdots{6}
    \foreach \i in {1,...,6} {
      \node[font=\small, ink, above] at ($(u\i)+(0,0.08)$) {$u_\i$};
      \node[font=\small, ink, below] at ($(v\i)-(0,0.08)$) {$v_\i$};}
    \node[font=\small] at (4.375,-2.3) {(b) the same graph unrolled: the dashed ends join up};
  \end{scope}
\end{tikzpicture}
\caption{The prism $L_6$. We shall mostly draw it unrolled, as in (b), with the top row $u_1,\dots,u_n$ (the inner
cycle), the bottom row $v_1,\dots,v_n$ and the edges leaving the right-hand end re-entering on the left.}
\label{fig:prism}
\end{figure}

Two classical numbers are attached to any graph. The \emph{chromatic polynomial} $\chi(q)$ counts the ways to colour
the vertices with $q$ available colours so that the two ends of every edge get different colours. An
\emph{acyclic orientation} is a choice of direction for every edge that creates no directed cycle: there is no way to
follow the arrows and come back to where you started. For the prism,
writing $\alpha(L_n)$ for the number of acyclic orientations,
\begin{align}
  \chi_{L_n}(q) &= (q^2-3q+3)^n+(q-1)(3-q)^n+(q-1)(1-q)^n+q^2-3q+1, \label{eq:chi}\\
  \alpha(L_n) &= 7^n-2\cdot4^n-2^{n+1}+5. \label{eq:acyc}
\end{align}
For the cube ($n=4$) these give $\chi(3)=114$ and $1862$ acyclic orientations. Both formulas hold for every
$n\ge2$; for $n=2$ the top and bottom edges are doubled, so $L_2$ is a square with its two horizontal sides
doubled. Table~\ref{tab:values} lists a few values.

\begin{table}[ht]
\centering
\begin{tabular}{rrrrr}
\toprule
$n$ & acyclic orientations & $\chi(2)$ & $\chi(3)$ & $\chi(4)$\\
\midrule
3 & 204 & 0 & 12 & 264\\
4 & 1\,862 & 2 & 114 & 2\,652\\
5 & 14\,700 & 0 & 180 & 16\,080\\
6 & 109\,334 & 2 & 858 & 119\,844\\
\bottomrule
\end{tabular}
\caption{Small values of \eqref{eq:chi} and \eqref{eq:acyc}.}
\label{tab:values}
\end{table}

The chromatic polynomial was found by Biggs, Damerell and Sands~\cite{BDS} from a recurrence; the usual modern
route is a transfer matrix, whose four eigenvalues are visible in \eqref{eq:chi}. Formula~\eqref{eq:acyc} follows
from \eqref{eq:chi} by Stanley's theorem~\cite{St73} that $(-1)^{|V|}\chi(-1)$ counts acyclic orientations. For
$q=3$ there is an elementary count by Blatter~\cite{Bl}, who counts closed walks of colour pairs using parity and the
binomial theorem; this note gives direct proofs for every $q$ and for the orientation count. Stanley's
additional exercises for \emph{Enumerative Combinatorics}~\cite{EC} ask (Chapter~4, Problem~7(b)) whether there are
direct combinatorial proofs. This note gives one for each formula, using nothing beyond counting and the binomial
theorem. The two proofs are independent, and the reader may start with either: Section~\ref{sec:orient} treats
orientations and Section~\ref{sec:colour} colourings.

\subsection*{A word about the shape of both answers}
Each formula has a large leading term and smaller corrections (for colourings, once $q\ge3$). In both proofs the leading term comes from a purely
\emph{local} count, made one column at a time, and the corrections measure what goes wrong when you travel all the
way round the prism and must arrive back where you started. Keeping that picture in mind makes the algebra read
itself.

\section{Acyclic orientations}\label{sec:orient}

\subsection{Notation}
Number the columns $1,\dots,n$ cyclically. Column $i$ has the \emph{rung} $u_iv_i$. Between columns $i$ and $i+1$ is
\emph{gap} $i$, made of the top edge $u_iu_{i+1}$ and the bottom edge $v_iv_{i+1}$. In an orientation a rung is
$\U$ (pointing up, $v_i\to u_i$) or $\D$ (down), and a horizontal edge is $\F$ (forward, from column $i$ to column
$i+1$) or $\B$ (backward). A gap is then one of $\F\F$, $\F\B$, $\B\F$, $\B\B$, writing the top edge first.

Square $i$ is the 4-cycle formed by rung $i$, gap $i$ and rung $i+1$. Following arrows round it, you can see that it
is a directed cycle in exactly two cases (Figure~\ref{fig:squares}):
\[
  (\text{rung } i,\ \text{gap } i,\ \text{rung } i+1) = (\U,\ \F\B,\ \D)\quad\text{or}\quad(\D,\ \B\F,\ \U).
\]
An orientation is \emph{square-free} if no square is directed. Throughout, a \emph{square} means one of these $n$
4-cycles; for $n=4$ the top and bottom 4-cycles are not squares in this sense.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
  \begin{scope}
    \fill[hot!12] (0,0) rectangle (1.6,1.6);
    \node[dot] (a) at (0,1.6) {}; \node[dot] (b) at (1.6,1.6) {};
    \node[dot] (c) at (0,0) {}; \node[dot] (d) at (1.6,0) {};
    \draw[arr] (c)--(a); \draw[arr] (a)--(b); \draw[arr] (b)--(d); \draw[arr] (d)--(c);
    \node[font=\small, left] at (0,0.8) {$\U$}; \node[font=\small, right] at (1.6,0.8) {$\D$};
    \node[font=\small, above] at (0.8,1.6) {$\F$}; \node[font=\small, below] at (0.8,0) {$\B$};
    \node[font=\small] at (0.8,-0.75) {$(\U,\F\B,\D)$};
  \end{scope}
  \begin{scope}[xshift=3.4cm]
    \fill[hot!12] (0,0) rectangle (1.6,1.6);
    \node[dot] (a) at (0,1.6) {}; \node[dot] (b) at (1.6,1.6) {};
    \node[dot] (c) at (0,0) {}; \node[dot] (d) at (1.6,0) {};
    \draw[arr] (a)--(c); \draw[arr] (c)--(d); \draw[arr] (d)--(b); \draw[arr] (b)--(a);
    \node[font=\small, left] at (0,0.8) {$\D$}; \node[font=\small, right] at (1.6,0.8) {$\U$};
    \node[font=\small, above] at (0.8,1.6) {$\B$}; \node[font=\small, below] at (0.8,0) {$\F$};
    \node[font=\small] at (0.8,-0.75) {$(\D,\B\F,\U)$};
  \end{scope}
\end{tikzpicture}
\caption{The only two ways for a square to be a directed cycle: clockwise and anticlockwise.}
\label{fig:squares}
\end{figure}

\subsection{Which cycles matter}

\begin{lemma}\label{lem:cycles}
An orientation of $L_n$ is acyclic if and only if it is square-free and has no directed \emph{winding} cycle, one
that uses exactly one horizontal edge in every gap. The horizontal edges of a directed winding cycle are all $\F$
(we call it \emph{forward}) or all $\B$ (\emph{backward}).
\end{lemma}

\begin{proof}
First we sort the cycles of $L_n$ (cycles are simple; for $n=2$ they include the $2$-cycles formed by two
parallel edges). Removing the four edges of two different gaps disconnects the graph, so a cycle
uses an even number of those four edges. Hence the number of edges a cycle uses in a gap has the same parity in every
gap.
\begin{itemize}
\item If a cycle used both edges of every gap, it would contain all $2n$ horizontal edges, which already give every
vertex degree two; it would be the top and bottom $n$-cycles together, which is two cycles, not one.
\item If it uses exactly one edge in every gap, it goes once round the prism. Travelling along a directed such cycle
you cross every gap in the same direction, so its horizontal edges are all $\F$ or all $\B$.
\item Otherwise it misses some gap, and lives in the ladder left when that gap is cut. In a ladder every cycle is the
boundary of a block of consecutive columns $i,\dots,j$: the rungs $i$ and $j$ together with both edges of the gaps
between them. Indeed the gaps it uses form an interval, since it is connected; by the parity fact it uses both edges
of each of them, as it uses none of the cut gap; and then degree two forces the two end rungs and rules out the rungs
in between.
\end{itemize}
Suppose such a boundary is directed, going right along the top and left along the bottom. Then every gap between
columns $i$ and $j$ is $\F\B$, rung $i$ is $\U$ and rung $j$ is $\D$. Reading the rungs from $i$ to $j$ we start with
$\U$ and end with $\D$, so somewhere a $\U$ is immediately followed by a $\D$, and that square is directed
(Figure~\ref{fig:rect}). The other direction is the mirror image. So a directed cycle that does not wind forces a
directed square, and the lemma follows.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
  \cols{5}
  \fill[hot!14] ($(u3)$) rectangle ($(v4)$);
  \foreach \i [evaluate=\i as \j using int(\i+1)] in {1,...,4} {\draw[arr] (u\i)--(u\j); \draw[arr] (v\j)--(v\i);}
  \draw[arr] (v1)--(u1); \draw[arr] (v2)--(u2); \draw[arr] (v3)--(u3);
  \draw[arr] (u4)--(v4); \draw[arr] (u5)--(v5);
  \pdots{5}
  \foreach \i/\r in {1/\U,2/\U,3/\U,4/\D,5/\D} \node[font=\small, ink] at ($(u\i)!0.5!(v\i)+(0.25,0)$) {$\r$};
  \node[font=\small, ink, above] at ($(u1)+(0,0.1)$) {column $i$};
  \node[font=\small, ink, above] at ($(u5)+(0,0.1)$) {column $j$};
\end{tikzpicture}
\caption{A directed boundary of columns $i,\dots,j$: all gaps $\F\B$, rung $i$ is $\U$, rung $j$ is $\D$. The rung
word $\U\U\U\D\D$ must switch from $\U$ to $\D$ somewhere, and the square at the switch (shaded) is directed.}
\label{fig:rect}
\end{figure}

\subsection{Square-free orientations}

\begin{lemma}\label{lem:sf}
There are $7^n+1$ square-free orientations of $L_n$.
\end{lemma}

\begin{proof}
Choose the rungs first. Look at gap $i$. If rungs $i$ and $i+1$ agree, no choice of the gap creates a directed
square, so the gap has $4$ choices. If they disagree, exactly one of the four choices is forbidden ($\F\B$ after
$\U\D$, $\B\F$ after $\D\U$), leaving $3$. Going round the cycle of rungs, the number $k$ of places where
neighbouring rungs disagree is even, and any even set of $k$ such places comes from exactly two rung words (choose
rung $1$; the rest follow). So the total is
\[
  \sum_{k\ \text{even}} 2\binom{n}{k}3^k4^{n-k} = (4+3)^n+(4-3)^n = 7^n+1.\qedhere
\]
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
  \cols{8}
  \foreach \i in {1,2,6,7,8} \draw[arr] (v\i)--(u\i);
  \foreach \i in {3,4,5} \draw[arr] (u\i)--(v\i);
  \foreach \i [evaluate=\i as \j using int(\i+1)] in {1,...,7} {
    \draw[soft, thick] (u\i)--(u\j); \draw[soft, thick] (v\i)--(v\j);}
  \draw[soft, thick, dashed] (u8)--++(0.62,0); \draw[soft, thick, dashed] (u1)--++(-0.62,0);
  \draw[soft, thick, dashed] (v8)--++(0.62,0); \draw[soft, thick, dashed] (v1)--++(-0.62,0);
  \pdots{8}
  \foreach \i/\r in {1/\U,2/\U,3/\D,4/\D,5/\D,6/\U,7/\U,8/\U}
    \node[font=\small, ink] at ($(u\i)!0.5!(v\i)+(0.25,0)$) {$\r$};
  \foreach \i/\c/\cc in {1/4/ink,2/3/hot,3/4/ink,4/4/ink,5/3/hot,6/4/ink,7/4/ink,8/4/ink} {
    \node[font=\small, text=\cc] at ($(v\i)+(0.625,-0.55)$) {$\c$};}
\end{tikzpicture}
\caption{Lemma~\ref{lem:sf}. With the rung word $\U\U\D\D\D\U\U\U$ fixed, each gap has $4$ admissible orientations
when its two rungs agree and $3$ when they differ (red). Round the cycle, the rungs change an even number of times.}
\label{fig:sf}
\end{figure}

\subsection{Winding cycles}

By Lemma~\ref{lem:cycles} the square-free orientations that are \emph{not} acyclic are those with a directed forward
or backward winding cycle. Write $W_\F$ and $W_\B$ for the numbers of square-free orientations with a forward and with
a backward winding cycle; reversing every arrow swaps the two, so $W_\F=W_\B$. Inclusion-exclusion gives
\begin{equation}\label{eq:ie}
  \alpha(L_n) = (7^n+1) - 2W_\F + W_{\F\B},
\end{equation}
where $W_{\F\B}$ counts the square-free orientations that have winding cycles in both directions.

\begin{lemma}\label{lem:both}
$W_{\F\B}=4$.
\end{lemma}

\begin{proof}
A forward cycle needs an $\F$ edge in every gap and a backward cycle a $\B$ edge, so every gap is $\F\B$ or $\B\F$. A
forward cycle must use the top edge in an $\F\B$ gap and the bottom edge in a $\B\F$ gap. If both kinds occur, take a
maximal run of $\F\B$ gaps: the forward cycle climbs at its left end (that rung is $\U$) and descends at its right end
(that rung is $\D$), so the run's boundary is a directed cycle, which is impossible in a square-free orientation (see
the proof of Lemma~\ref{lem:cycles}). So all gaps are $\F\B$ or all are $\B\F$, and then no $\U$ may be followed by a
$\D$ (or the reverse), which forces all rungs to be equal. That leaves $2\times2$ orientations, and each really has
both cycles: the top cycle and the bottom cycle.
\end{proof}

It remains to show that $W_\F=4^n+2^n$. Then \eqref{eq:ie} gives
$7^n+1-2(4^n+2^n)+4=7^n-2\cdot4^n-2^{n+1}+5$, which is \eqref{eq:acyc}.

A $\B\B$ gap blocks every forward cycle, so only $\F\F$, $\F\B$, $\B\F$ occur. If every gap is $\F\F$, the top cycle
is a forward cycle whatever the rungs, and no square can be directed: that gives $2^n$ orientations. The real work is
the following.

\begin{proposition}\label{prop:L}
The square-free orientations that have a forward winding cycle and at least one gap of type $\F\B$ or $\B\F$ number
exactly $4^n$.
\end{proposition}

The number $4^n$ is also the number of ways to orient the $2n$ horizontal edges alone, which is suggestive, but we know
no column-by-column matching between the two: the existence of a forward cycle is a global property. The proof has two
steps. First we turn the orientation into a simpler object, a labelled ring. Then we count labelled rings by cutting
words.

\subsection{From the prism to a labelled ring}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
  \cols{6}
  \draw[route, line width=4pt, opacity=0.35, line cap=round]
    (u1)--(u2)--(u3)--(v3)--(v4)--(v5)--(v6)--(u6)--++(0.62,0);
  \draw[route, line width=4pt, opacity=0.35, line cap=round] ($(u1)+(-0.62,0)$)--(u1);
  \draw[arr] (u1)--(u2); \draw[arr] (v2)--(v1);
  \draw[arr] (u2)--(u3); \draw[arr] (v2)--(v3);
  \draw[arr] (u4)--(u3); \draw[arr] (v3)--(v4);
  \draw[arr] (u5)--(u4); \draw[arr] (v4)--(v5);
  \draw[arr] (u5)--(u6); \draw[arr] (v5)--(v6);
  \wrapF{u6}{u1} \wrapB{v6}{v1}
  \foreach \i in {1,2,6} \draw[arr] (v\i)--(u\i);
  \foreach \i in {3,4,5} \draw[arr] (u\i)--(v\i);
  \pdots{6}
  \foreach \i/\g in {1/\F\B,2/\F\F,3/\B\F,4/\B\F,5/\F\F,6/\F\B}
    \node[font=\small, ink] at ($(v\i)+(0.625,-0.5)$) {$\g$};
  \foreach \i/\g in {1/\HH,2/\NN,3/\LL,4/\LL,5/\NN,6/\HH}
    \node[font=\small, hot] at ($(v\i)+(0.625,-0.95)$) {$\g$};
  \foreach \i/\r in {1/\U,2/\U,3/\D,4/\D,5/\D,6/\U}
    \node[font=\small, ink] at ($(u\i)!0.5!(v\i)+(0.25,0)$) {$\r$};
\end{tikzpicture}
\caption{A square-free orientation of $L_6$ with a forward winding cycle (shaded). The cycle must use the top edge in
gaps $1$ and $6$ (type $\F\B$) and the bottom edge in gaps $3$ and $4$ (type $\B\F$). It descends through the $\D$ rung
in column $3$ and climbs through the $\U$ rung in column $6$. Below each gap is its type and its ring label.}
\label{fig:route}
\end{figure}

Look at Figure~\ref{fig:route}. A forward cycle is determined by choosing, in each gap, whether to use the top or the
bottom edge. In an $\F\B$ gap it has to use the top; call such a gap $\HH$ (high). In a $\B\F$ gap it has to use the
bottom; call it $\LL$ (low). In an $\F\F$ gap it may use either; call it $\NN$ (neutral). To change from the top to the
bottom between gaps $i-1$ and $i$ it needs rung $i$ to be $\D$; to change from the bottom to the top it needs a $\U$.

Now build a ring with one vertex $s_i$ for each gap, labelled $\HH$, $\NN$ or $\LL$, and one edge between $s_{i-1}$ and
$s_i$ for each rung $i$, directed
\[
  s_{i-1}\to s_i \ \text{ if rung } i \text{ is } \U, \qquad s_i\to s_{i-1}\ \text{ if rung } i \text{ is } \D.
\]
Figure~\ref{fig:ring} shows the ring of Figure~\ref{fig:route}.

\begin{lemma}\label{lem:ring}
This correspondence is a bijection between square-free orientations of $L_n$ with no $\B\B$ gap and \emph{labelled
rings}: oriented $n$-cycles with labels in $\{\HH,\NN,\LL\}$ in which no $\HH$ is a sink and no $\LL$ is a source.
The orientation has a forward winding cycle exactly when the ring has no directed path from an $\HH$ to an $\LL$.
\end{lemma}

\begin{proof}
Square $i$ is directed exactly when gap $i$ is $\F\B$ with rungs $\U$ then $\D$, that is, when $s_i$ is an $\HH$ with
both ring edges pointing into it; or when gap $i$ is $\B\F$ with rungs $\D$ then $\U$, that is, when $s_i$ is an
$\LL$ with both ring edges pointing out. This is the first claim.

For the second, record a forward route by writing $0$ on $s_i$ if it uses the top edge of gap $i$ and $1$ if it uses
the bottom. The rules above say: every $\HH$ carries $0$, every $\LL$ carries $1$, and along every ring edge the
number never goes up from $0$ to $1$ (going from the top to the bottom between gaps $i-1$ and $i$ needs rung $i$ to be
$\D$, which points the ring edge from $s_i$ to $s_{i-1}$). If there is a directed path from an $\HH$ to an $\LL$, the
$0$ would have to travel along it to the $\LL$, which is impossible. If there is no such path, write $0$ on every
vertex that can be reached from an $\HH$ and $1$ elsewhere: this satisfies every rule, so it is a forward route.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
  \foreach \k/\lab/\col in {1/\HH/hot,2/\NN/hot,3/\LL/cool,4/\LL/cool,5/\NN/cool,6/\HH/hot} {
    \coordinate (s\k) at ({150-60*(\k-1)}:1.55);
    \node[circle, draw=\col, fill=\col!18, thick, inner sep=1.8pt, font=\small] (n\k) at (s\k) {$\lab$};
    \node[font=\scriptsize, ink] at ($(s\k)!-0.33!(0,0)$) {$s_\k$};}
  \draw[arr, shorten >=7pt, shorten <=7pt] (s6)--(s1);
  \draw[arr, shorten >=7pt, shorten <=7pt] (s1)--(s2);
  \draw[arr, shorten >=7pt, shorten <=7pt] (s3)--(s2);
  \draw[arr, shorten >=7pt, shorten <=7pt] (s4)--(s3);
  \draw[arr, shorten >=7pt, shorten <=7pt] (s5)--(s4);
  \draw[arr, shorten >=7pt, shorten <=7pt] (s5)--(s6);
  \node[font=\small, text width=6.2cm, align=left] at (5.4,0) {Red: reachable from an $\HH$.\\ Blue: an $\LL$ is
  reachable from it.\\ Both edges between the classes run from blue into red, and no arrow leads from an $\HH$ to an
  $\LL$: the forward cycle exists.};
\end{tikzpicture}
\caption{The labelled ring of Figure~\ref{fig:route}. Each vertex is a gap, each edge a rung.}
\label{fig:ring}
\end{figure}

So Proposition~\ref{prop:L} says: \emph{the labelled rings with at least one label other than $\NN$ and no directed
path from an $\HH$ to an $\LL$ number $4^n$.} Call these rings \emph{good}.

\subsection{Three colours on the ring}

In a good ring, colour a vertex \emph{red} if it can be reached from an $\HH$ (the $\HH$'s themselves included),
\emph{blue} if an $\LL$ can be reached from it, and \emph{grey} otherwise. No vertex is both red and blue, since that
would give a path from an $\HH$ to an $\LL$. An arrow leaving a red vertex ends at a red vertex, and an arrow entering a
blue vertex starts at a blue one. So every edge between two colour classes runs \emph{downhill}, in the order
\[
  \text{blue} \;>\; \text{grey} \;>\; \text{red}.
\]
Cut the ring into maximal arcs of one colour (Figure~\ref{fig:arcs}). Everything about a good ring can be read arc by
arc.

\begin{figure}[ht]
\centering
\begin{tikzpicture}
  \foreach \x/\c in {0/cool,1/cool,2/cool,3/mid,4/mid,5/hot,6/hot,7/hot,8/hot,9/cool} {
    \node[circle, draw=\c, fill=\c!20, thick, inner sep=3pt] (a\x) at (1.05*\x,0) {};}
  \draw[arr, shorten >=6pt, shorten <=6pt] (a1)--(a0);
  \draw[arr, shorten >=6pt, shorten <=6pt] (a1)--(a2);
  \draw[arr, shorten >=6pt, shorten <=6pt, very thick] (a2)--(a3);
  \draw[arr, shorten >=6pt, shorten <=6pt] (a4)--(a3);
  \draw[arr, shorten >=6pt, shorten <=6pt, very thick] (a4)--(a5);
  \draw[arr, shorten >=6pt, shorten <=6pt] (a5)--(a6);
  \draw[arr, shorten >=6pt, shorten <=6pt] (a7)--(a6);
  \draw[arr, shorten >=6pt, shorten <=6pt] (a7)--(a8);
  \draw[arr, shorten >=6pt, shorten <=6pt, very thick] (a9)--(a8);
  \foreach \x/\l in {0/\LL,1/\NN,2/\LL,3/\NN,4/\NN,5/\HH,6/\NN,7/\HH,8/\NN,9/\LL}
    \node[font=\small, ink] at ($(a\x)+(0,-0.45)$) {$\l$};
  \draw[decorate, decoration={brace, amplitude=4pt}, ink] (-0.2,0.35)--(2.3,0.35) node[midway, above=4pt, font=\small] {blue};
  \draw[decorate, decoration={brace, amplitude=4pt}, ink] (2.95,0.35)--(4.4,0.35) node[midway, above=4pt, font=\small] {grey};
  \draw[decorate, decoration={brace, amplitude=4pt}, ink] (5.05,0.35)--(8.6,0.35) node[midway, above=4pt, font=\small] {red};
\end{tikzpicture}
\caption{A stretch of a good ring cut into colour arcs. Thick arrows cross between classes and always run downhill:
blue to grey to red, or blue straight to red. Inside the red arc, the vertices with no arrow coming in are $\HH$ and
those with no arrow going out are $\NN$.}
\label{fig:arcs}
\end{figure}

\begin{lemma}\label{lem:arcs}
\begin{enumerate}
\item A red arc of $m$ vertices (not the whole ring) has exactly $2\cdot3^{m-2}$ possible internal arrows and labels;
in particular $m\ge2$. The same holds for blue arcs.
\item A grey arc of $m$ vertices has $2^{m-1}$: every label is $\NN$ and the internal arrows are free.
\item Conversely, any choice of colour arcs using at least two colours (red and blue arcs of length at least $2$),
of their contents as above, and of downhill arrows between them, is a good ring with exactly these colours.
\item If the whole ring is red there are $3^n-1$ good rings; the same if it is all blue. If it is all grey every label
is $\NN$, so it is not good.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) Both edges at the ends of a red arc point into it, from outside. A red vertex with no arrow coming in from inside
the arc cannot be reached from any other $\HH$, so it must be an $\HH$ itself. An $\HH$ must have an arrow going out
(it is not a sink), and that arrow is inside the arc. A red vertex with no arrow going out cannot be an $\HH$, so it is
$\NN$. Every other red vertex, with one arrow in and one out inside the arc, may be $\HH$ or $\NN$. Conversely, with
these labels every vertex of the arc can be traced backwards to an $\HH$, so the colours are right. A single red vertex
would have no arrow out at all and would have to be an $\HH$: impossible. For $m\ge2$, choose the direction of the
first internal edge (2 ways); after that, at each of the $m-2$ inner vertices the next edge either continues in the
same direction (the vertex passes the arrow on, and has two possible labels) or turns (one label), $3$ choices in all;
the two end labels are forced. That gives $2\cdot3^{m-2}$. Blue arcs are the mirror image, with $\HH$ and $\LL$
exchanged and every arrow reversed.

(2) and (3) are immediate from the downhill rule: no arrow leaves the red class or enters the blue one, so reaching
from an $\HH$ and reaching to an $\LL$ never cross an arc boundary the wrong way.

(4) On an all-red ring the vertices with no arrow in are $\HH$, those with no arrow out are $\NN$, the others are free,
and there must be at least one $\HH$. Summing $2^{\#\text{pass-through vertices}}$ over the orientations of an
$n$-cycle is the same parity count as Lemma~\ref{lem:sf}, with $2$ and $1$ in place of $4$ and $3$: if the edge
directions change at $k$ places round the cycle, $k$ is even, each set of $k$ places comes from two orientations, and
$n-k$ vertices pass the arrow on, so the sum is $2\sum_{k\ \text{even}}\binom nk2^{n-k}=3^n+1$. The two orientations that go round the cycle have no turning point, and labelling every vertex $\NN$ there
gives no $\HH$ at all, so we subtract $2$.
\end{proof}

\subsection{Cutting words into blocks}

Now we match good rings with words. Take a word of length $n$ in the letters $\lt{u},\lt{v},\lt{w},\lt{z}$, written
round a circle (the positions are numbered, so rotations count as different words). Cut it between two neighbouring
letters whenever the first is $\lt{u}$ or $\lt{v}$ and the second is $\lt{v}$, $\lt{w}$ or $\lt{z}$
(Figure~\ref{fig:blocks}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}
  \foreach \x/\l/\c in {0/w/hot,1/z/hot,2/u/hot,3/u/hot,4/v/mid,5/u/mid,6/z/cool,7/w/cool,8/v/cool,9/u/cool} {
    \node[draw=\c, fill=\c!14, thick, minimum size=7mm, font=\sffamily] (b\x) at (0.8*\x,0) {\l};}
  \foreach \x in {3.5,5.5} \draw[hot, very thick] (0.8*\x,-0.55)--(0.8*\x,0.55);
  \draw[hot, very thick] (-0.4,-0.55)--(-0.4,0.55); \draw[hot, very thick] (7.6,-0.55)--(7.6,0.55);
  \node[font=\small] at (1.2,-0.95) {red block};
  \node[font=\small] at (3.6,-0.95) {grey block};
  \node[font=\small] at (6.0,-0.95) {blue block};
  \node[font=\small, ink] at (3.6,0.95) {the two outer bars are the same cut: the word closes up};
\end{tikzpicture}
\caption{The word $\lt{wzuuvuzwvu}$ cut into blocks $\lt{wzuu}\mid\lt{vu}\mid\lt{zwvu}$. Every block has one of
three shapes.}
\label{fig:blocks}
\end{figure}

If there is at least one cut, every block starts with $\lt{v}$, $\lt{w}$ or $\lt{z}$ and ends with $\lt{u}$ or
$\lt{v}$, and inside a block every letter after a $\lt{u}$ or a $\lt{v}$ must be $\lt{u}$ (otherwise there would be a
cut). So every block has one of three shapes:
\[
  \underbrace{\lt{v}\lt{u}\cdots\lt{u}}_{\text{grey}},\qquad
  \underbrace{(\text{one or more of } \lt{w},\lt{z})\,\lt{u}\cdots\lt{u}}_{\text{red: at least one } \lt{u}},\qquad
  \underbrace{(\text{one or more of } \lt{w},\lt{z})\,\lt{v}\lt{u}\cdots\lt{u}}_{\text{blue}}.
\]
Give each letter the colour of its block, and merge neighbouring blocks of the same colour into arcs. For example
$\lt{wuzuvu}$ is cut as $\lt{wu}\mid\lt{zu}\mid\lt{vu}$: the first two blocks are red and merge into a red arc of four
letters, followed by a grey arc of two.

\begin{lemma}\label{lem:blocks}
For each way of colouring the $n$ positions with at least two colours, the words inducing that colouring are as
numerous as the good rings inducing it.
\end{lemma}

\begin{proof}
It is enough to count one arc at a time, because a change of colour always happens at a cut (an arc ends in
$\lt{u}$ or $\lt{v}$ and the next begins with $\lt{v}$, $\lt{w}$ or $\lt{z}$), so the arcs can be chosen
independently.
\begin{itemize}
\item A grey arc of $m$ letters is a run of grey blocks, that is, any word in $\lt{u},\lt{v}$ that starts with
$\lt{v}$: there are $2^{m-1}$.
\item A red arc is a run of red blocks, that is, any word in $\lt{u},\lt{w},\lt{z}$ that starts with $\lt{w}$ or
$\lt{z}$ and ends with $\lt{u}$; such a word splits into red blocks in exactly one way. There are $2\cdot3^{m-2}$ of
them (two choices for the first letter, one for the last, three for each of the others), and none of length $1$.
\item A blue arc is a red arc in which the first $\lt{u}$ of each run of $\lt{u}$'s has been changed to $\lt{v}$, so
again there are $2\cdot3^{m-2}$.
\end{itemize}
These are exactly the counts of Lemma~\ref{lem:arcs}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:L}]
By Lemma~\ref{lem:blocks}, good rings with at least two colours and words whose blocks have at least two colours are
equally many. The remaining words are of four kinds: those with no cut at all ($2^n$ words in $\lt{w},\lt{z}$, and
$\lt{u}\lt{u}\cdots\lt{u}$, since a $\lt{u}$ or $\lt{v}$ with no cut after it forces the rest of the circle to be
$\lt{u}$), those whose blocks are all grey ($2^n-1$), all red ($3^n-2^n-1$: the words in $\lt{u},\lt{w},\lt{z}$
containing a $\lt{u}$ and a $\lt{w}$ or $\lt{z}$) and all blue (the same number). These add up to
$2^n+1+2^n-1+2(3^n-2^n-1)=2(3^n-1)$, which by Lemma~\ref{lem:arcs}(4) is the number of good rings of one colour. So
good rings and words are equinumerous, and there are $4^n$ words.
\end{proof}

This completes the proof of \eqref{eq:acyc}: $W_\F=2^n+4^n$, and \eqref{eq:ie} does the rest.

\section{The chromatic polynomial}\label{sec:colour}

\subsection{Columns and gaps}
A proper colouring of $L_n$ is a cyclic sequence of \emph{columns} $c_i=(a_i,b_i)$, where $a_i$ is the colour of
$u_i$ and $b_i$ that of $v_i$. Each column has $a_i\ne b_i$ (the rung), so there are $N=q(q-1)$ possible columns, and
consecutive columns satisfy $a_{i+1}\ne a_i$ and $b_{i+1}\ne b_i$ (the gap).

The condition at a gap is a product of two \emph{not-equal} conditions, and we expand it in the usual
inclusion-exclusion way:
\[
  [a'\ne a]\,[b'\ne b] = 1 - [a'=a] - [b'=b] + [a'=a][b'=b].
\]
Each of the four terms says something simple about the next column $(a',b')$. Accordingly we give every gap one of
four \emph{types} (Figure~\ref{fig:types}):
\begin{itemize}
\item \emph{free}, sign $+$: the next column may be any column;
\item \emph{top}, sign $-$: the bottom colour is kept and the top is chosen afresh, as any colour other than the
bottom one (it may happen to equal the old top);
\item \emph{bottom}, sign $-$: the top is kept and the bottom is chosen afresh;
\item \emph{stay}, sign $+$: the next column equals this one.
\end{itemize}
Then $\chi_{L_n}(q)$ is the signed number of pairs (a type for every gap, a cyclic sequence of columns that obeys the
types). The point is that each type is much easier to handle than the original condition.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[col/.style={circle, draw=ink, thick, minimum size=6mm, font=\small}]
  \foreach \x/\name/\ta/\tb/\na/\nb/\sg in {0/free/a/b/x/y/+,3.1/top/a/b/x/b/-,6.2/bottom/a/b/a/y/-,9.3/stay/a/b/a/b/+} {
    \node[col, fill=hot!15] at (\x,1) {$\ta$}; \node[col, fill=cool!15] at (\x,0) {$\tb$};
    \node[col, fill=hot!15] at (\x+1.3,1) {$\na$}; \node[col, fill=cool!15] at (\x+1.3,0) {$\nb$};
    \draw[ink, thick] (\x,0.7)--(\x,0.3); \draw[ink, thick] (\x+1.3,0.7)--(\x+1.3,0.3);
    \node[font=\small] at (\x+0.65,-0.75) {\name\ ($\sg$)};}
\end{tikzpicture}
\caption{The four gap types, from a column $(a,b)$ to the next. Here $x$ and $y$ are fresh choices: $x\ne b$ for the
top type, $y\ne a$ for the bottom type, and any column $(x,y)$ with $x\ne y$ for the free type.}
\label{fig:types}
\end{figure}

\subsection{Type words with a free gap}

\begin{lemma}\label{lem:free}
The type words containing at least one free gap contribute $(q^2-3q+3)^n-(3-2q)^n$.
\end{lemma}

\begin{proof}
A free gap forgets the past: the column after it may be anything, $N$ choices. Between two free gaps, look at what
happens from a given column at a gap of type top, bottom or stay. The signed number of possible next columns is
$-(q-1)-(q-1)+1=3-2q$, and this does not depend on the column. So for each fixed set of $k\ge1$ free positions, cut the cyclic sequence at the free gaps: each of the $k$ pieces
starts with a column chosen freely, in $N$ ways, and has no condition at its end, because the next gap is free;
summing over top, bottom and stay at all the remaining positions contributes $N^k(3-2q)^{n-k}$ in total, and summing over the positions of the free gaps,
\[
  \sum_{k\ge1}\binom nk N^k(3-2q)^{n-k}=(N+3-2q)^n-(3-2q)^n=(q^2-3q+3)^n-(3-2q)^n.\qedhere
\]
\end{proof}

This is already the leading term of \eqref{eq:chi}. It is the local count: $q^2-3q+3$ is the number of columns that
may follow any given column. The rest of the formula must come from type words with no free gap, in which a column
is carried all the way round the prism and has to return to itself.

\subsection{Type words with no free gap}

Suppose no gap is free. The stay gaps change nothing, so only the cyclic word $w$ in the letters $\lt{t}$ (top) and
$\lt{b}$ (bottom) formed by the other gaps matters; its positions keep their numbering, so rotations are not
identified. Let it have length $m$, so the sign is $(-1)^m$, and let $f(w)$ be
the number of cyclic column sequences that obey it.

\begin{lemma}\label{lem:runs}
If $w$ uses only one letter, $f(w)=q(q-1)^m$. If it uses both, it has an even number $r\ge2$ of cyclic runs and
\[
  f(w)=(q-1)^{m-r}\,\chi_{C_r}(q)=(q-1)^{m-r}\bigl((q-1)^r+(q-1)\bigr).
\]
\end{lemma}

\begin{proof}
If $w$ is all $\lt{t}$, the bottom colour never changes ($q$ choices) and the top is chosen afresh $m$ times, each
time from the $q-1$ colours other than the bottom one; the last choice has to bring the top back to its starting
value, and it determines that value, so $f(w)=q(q-1)^m$.

Otherwise, think of the runs of equal letters (Figure~\ref{fig:runs}). Within a run of length $\ell$ of $\lt{t}$'s
the top is re-chosen $\ell$ times; only the last value matters for what follows, and the first $\ell-1$ choices are
free ($q-1$ each). The last values of the $r$ runs, read round the circle, alternate between a top colour and a
bottom colour, and each must differ from the current colour on the other side, which is the last value of the
previous run. So they form a proper colouring of the cycle $C_r$, and every such colouring arises. There are
$\chi_{C_r}(q)=(q-1)^r+(-1)^r(q-1)$ of these, with $r$ even.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}
  \foreach \x/\l/\c in {0/t/hot,1/t/hot,2/t/hot,3/b/cool,4/b/cool,5/t/hot,6/b/cool,7/b/cool} {
    \node[draw=ink, thick, minimum size=6.5mm, font=\sffamily, fill=\c!15] (w\x) at (0.75*\x,0) {\l};}
  \draw[decorate, decoration={brace, amplitude=4pt, mirror}, ink] (-0.3,-0.45)--(1.8,-0.45) node[midway, below=4pt, font=\small] {$x_1$};
  \draw[decorate, decoration={brace, amplitude=4pt, mirror}, ink] (1.95,-0.45)--(3.3,-0.45) node[midway, below=4pt, font=\small] {$y_1$};
  \draw[decorate, decoration={brace, amplitude=4pt, mirror}, ink] (3.45,-0.45)--(4.05,-0.45) node[midway, below=4pt, font=\small] {$x_2$};
  \draw[decorate, decoration={brace, amplitude=4pt, mirror}, ink] (4.2,-0.45)--(5.55,-0.45) node[midway, below=4pt, font=\small] {$y_2$};
  \begin{scope}[xshift=8.3cm]
    \foreach \k/\l/\c in {1/x_1/hot,2/y_1/cool,3/x_2/hot,4/y_2/cool} {
      \node[circle, draw=\c, fill=\c!18, thick, inner sep=1.2pt, font=\small] (c\k) at ({135-90*(\k-1)}:1) {$\l$};}
    \draw[ink, thick] (c1)--(c2)--(c3)--(c4)--(c1);
    \node[font=\small] at (0,-1.6) {a proper colouring of $C_4$};
  \end{scope}
\end{tikzpicture}
\caption{The word $\lt{tttbbtbb}$ has $r=4$ runs. Only the final colour of each run matters: $x_1,x_2$ for the top,
$y_1,y_2$ for the bottom. Neighbours round the circle must differ, so $(x_1,y_1,x_2,y_2)$ is a proper colouring of
$C_4$; the other $m-r=4$ choices are free, $q-1$ ways each.}
\label{fig:runs}
\end{figure}

\begin{lemma}\label{lem:sumruns}
For $m\ge1$, $\displaystyle\sum_{w\in\{\lt{t},\lt{b}\}^m} f(w) = 2^m(q-1)^m+(q-1)\bigl(q^m+(q-2)^m\bigr)$.
\end{lemma}

\begin{proof}
Write $k(w)$ for the number of places where the letter changes, going round $w$ cyclically: $k(w)=r$ for a word
with both letters, and $k(w)=0$ for the two constant words. By Lemma~\ref{lem:runs}, in every case
$f(w)=(q-1)^m+(q-1)^{m-k(w)+1}$. Summing the first part gives $2^m(q-1)^m$. For the second, $(q-1)^{m-k(w)}$ is a
product over the $m$ positions of the word: a factor $q-1$ wherever a letter repeats the one before it and a factor
$1$ wherever it changes. Summing this over all words is the parity count of Lemma~\ref{lem:sf} once more: the number of
changes is even, and each set of change positions comes from two words, so
\[
  \sum_{w}(q-1)^{m-k(w)}=\sum_{k\ \text{even}}2\binom mk(q-1)^{m-k}=q^m+(q-2)^m .
\]
Multiplying by $q-1$ gives the second part.
\end{proof}

\subsection{Putting it together}
With no gap free, a type word is a choice of $m$ positions for the letters $\lt{t},\lt{b}$ (sign $(-1)^m$) and stay
everywhere else. For $m=0$ (all stay) the column sequences are the $N=q(q-1)$ constant ones, which is
$q^2-3q+1$ more than the right-hand side of Lemma~\ref{lem:sumruns} would give at $m=0$, namely $1+2(q-1)$. So the
type words with no free gap contribute
\[
  \sum_{m=0}^n\binom nm(-1)^m\Bigl(2^m(q-1)^m+(q-1)\bigl(q^m+(q-2)^m\bigr)\Bigr)+(q^2-3q+1),
\]
which by the binomial theorem is
\[
  (3-2q)^n+(q-1)(1-q)^n+(q-1)(3-q)^n+q^2-3q+1 .
\]
Adding Lemma~\ref{lem:free}, the two terms $(3-2q)^n$ cancel, and we obtain \eqref{eq:chi} for every positive
integer $q$, hence as an identity of polynomials. \qed

\section{Remarks}

\begin{enumerate}
\item In both proofs the dominant exponential (for colourings, once $q\ge3$) is a local count. For orientations, $7$ is the number of ways, given
one rung, to orient the next gap and the next rung without creating a directed square; for colourings, $q^2-3q+3$ is the number of
columns that may follow a given column. The corrections come from configurations that must close up after going once
round the prism: winding cycles in the first proof, type words without a free gap in the second.
\item The orientation proof never uses \eqref{eq:chi}, and the colouring proof never uses orientations, so together
they also give a direct proof of the instance $(-1)^{2n}\chi_{L_n}(-1)=7^n-2\cdot4^n-2^{n+1}+5$ of Stanley's
theorem~\cite{St73} for this family.
\end{enumerate}

\emph{Verification.} Two programs that share no code check every count of the note exhaustively. The first
(Claude) enumerates all orientations of $L_n$ for $3\le n\le6$, checks that acyclic orientations are square-free,
and checks the count of Lemma~\ref{lem:sf} and formula~\eqref{eq:acyc}, runs the block correspondence of Lemma~\ref{lem:blocks} and its inverse for $n\le7$, and checks each
step of Section~\ref{sec:colour} against direct counts of colourings. The second (Codex), written from this note alone,
enumerates all $8^n$ orientations for $2\le n\le7$, tests acyclicity on the graph itself against the criterion of
Lemma~\ref{lem:cycles} orientation by orientation, checks the correspondence of
Lemma~\ref{lem:ring} in both directions, every count of Section~\ref{sec:orient}, and the chromatic polynomial and the
lemmas of Section~\ref{sec:colour} at $q=0,1,\dots,2n$, which for each $n$ checked determines the polynomial.
Six planted errors in each program are rejected. The whole note is also formalised in Lean~4 with Mathlib, using only the
standard axioms, from Lemma~\ref{lem:cycles} to the two formulas (\ref{eq:chi}) and (\ref{eq:acyc}); the inclusion-exclusion over gap types of
Section~\ref{sec:colour} is written there with matrices, a column-to-column matrix for each type, and colourings
counted as traces.

\emph{Use of AI.} Proposition~\ref{prop:L} was proved by OpenAI's Codex (GPT-6.1): the reduction to rings
(Lemma~\ref{lem:ring}) and the block correspondence (Lemma~\ref{lem:blocks}) are its, from a brief prepared with
Anthropic's Claude (Opus 5.5). Claude found the rest (Lemmas~\ref{lem:cycles}, \ref{lem:sf} and~\ref{lem:both}, the
arc count of Lemma~\ref{lem:arcs}, and Section~\ref{sec:colour}), wrote the first verification program and the Lean
formalisation, and drafted this note; Codex checked both halves of the proof independently, wrote the second
verification program, and refereed the note. The author directed the work and is responsible for its content.

\end{document}